\documentclass[11pt]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{mathtools}
\usepackage{newtxtext,newtxmath} 
\usepackage{microtype}
\DeclareMicrotypeSet[protrusion]{notmono}{family={rm*,sf*}} 
\UseMicrotypeSet[protrusion]{notmono}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{doi} 
\usepackage{cleveref}

\hypersetup{
  colorlinks,
  allcolors=[HTML]{1D4F91},
  pdftitle={How often does more data improve a least squares estimate?},
  pdfauthor={Jose Storopoli},
  pdfkeywords={Pitman closeness, linear regression, nested samples, linear contrasts, exchangeability, volume sampling},
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000 }

\newcommand{\RR}{\mathbb{R}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}

\title[How often does more data improve least squares?]{How often does more data improve a least squares estimate?}
\author{Jose Storopoli}
\email{jose@storopoli.com}
\keywords{Pitman closeness, linear regression, nested samples, linear contrasts, exchangeability, volume sampling}
\subjclass[2020]{62J05, 62F10}
\date{January 2027}

\begin{document}
\begin{abstract}
Fit a line through two observations and refit it by least squares after
collecting two more. The probability that the slope is now at least as
close to its target can be arbitrarily close to one sixth. More generally,
suppose every $d$ design rows among $n>d$ independent, identically
distributed observations are linearly independent almost surely.
For any fixed nonzero linear contrast, the probability that the full
least squares estimate is no farther from a fixed target than the
estimate from the first $d$ rows is at least $1/\binom nd$. This
bound follows by averaging exact fits and counting subsets. We prove
sharpness at the true contrast even for bounded observations with a
linear conditional mean and constant positive conditional variance.
For an initial sample of $m>d$ rows the infimum is at most
$\tbinom md/\tbinom nd$, and it equals $m/n$ when $d=1$ and $m$
divides $n$.
For the slope from two observations versus four, uniform predictors
raise the guarantee to at least $5/18$. With errors independent of
the uniform predictors, the sharp infimum is approximately $0.477$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Double a sample and recompute its mean. What is the chance that the
new mean is at least as close to the population mean as the old one?
For independent observations from a common distribution with a finite
mean, the answer is at least one half. The new mean lies between the
means of the two halves, so it cannot be farther from the target than
both. By symmetry, each half has the same chance of being the one
that benefits from pooling.

Now fit a line through two observations and refit it by least squares
after collecting two more. The same argument would work for the slope
if the full slope lay between the slopes of the two halves. In fact,
the full slope averages slopes from \emph{all six} pairs, including
the four that cross the split. The guarantee falls to one sixth, and
it can fall that far even when the conditional mean is linear and the
conditional variance is constant.

Let $(X_i,Y_i)$, $1\le i\le n$, be independent copies of a random
pair in $\RR^d\times\RR$, with $n>d\ge1$. Write $X$ for the matrix
with rows $X_i^\top$ and $Y$ for the response vector. Assume that
every $d$ rows of $X$ are linearly independent almost surely. For
$S\subseteq[n]=\{1,\ldots,n\}$ of size at least $d$, use subscripts
to restrict the data to $S$ and put
\[
  \widehat\beta_S=(X_S^\top X_S)^{-1}X_S^\top Y_S,\qquad
  T_S=c^\top\widehat\beta_S,
\]
where $c\in\RR^d$ is fixed and nonzero. For a fixed target
$\theta\in\RR$, define
\[
  p_{m,n}=\PP\bigl\{|T_{[n]}-\theta|\le |T_{[m]}-\theta|\bigr\},
  \qquad d\le m<n .
\]
The two fits share the first $m$ observations. We count ties as
successes: if $Y=X\beta$ and $\theta=c^\top\beta$, every fit is exact
and the probability of strict improvement is zero.

\begin{theorem}\label{thm:main}
For every such law, contrast and target,
\[
  p_{d,n}\ge \binom nd^{-1}.
\]
For fixed $c,\beta\in\RR^d$ with $c\ne0$ and
$c^\top\beta=\theta$, the right side is the infimum even over bounded
pairs satisfying
\[
  \EE(Y_i\mid X_i)=X_i^\top\beta,\qquad
  \operatorname{Var}(Y_i\mid X_i)=\sigma^2>0 .
\]
It remains the infimum when $\sigma^2>0$ is fixed in advance.
The error distribution may depend on the regressors.
\end{theorem}

Thus for five coefficients, doubling the sample from five observations
to ten can give a probability arbitrarily close to $1/252$. The
theorem concerns the frequency of improvement, not its size.
In the linear model above, conditional mean squared error never
increases upon refitting, by the orthogonality calculation in
\cref{sec:ordinary}. The initial fit can nonetheless be closer to
the target far more often. \Cref{prop:larger} extends the
comparison to initial samples with more than $d$ rows.

Work on learning curves also asks whether more data help, but
measures expected prediction risk. For suitable distributions this
risk can increase with the sample size for least squares without an
intercept \citep[Theorem~2]{loog}, and for minimum-norm least squares
when there are more coefficients than observations \citep{nakkiran}.
We instead measure the probability that the refit on nested samples
brings one contrast closer to its target, with at least $d$ rows in
each fit.

This distinction underlies comparisons by Pitman closeness. Earlier
work asks how increasing the sample size affects the probability of
improved accuracy \citep{webb}
and the concentration of location estimators about a center of
symmetry \citep{bose}.
In regression, adding data can worsen estimates and even destroy
strong consistency for some design sequences \citep{denboer}.
Under normality, the best linear unbiased estimator is also
Pitman-closest among linear unbiased estimators \citep{fountain}.
When the errors conditional on the design are independent centered
normals of common variance, this favors least squares; see
\cref{sec:ordinary}. Our starting point is the representation of
least squares as a determinant-weighted average of the fits on all
subsets of a fixed size, whether that size is $d$ or larger
\citep[Theorem~1]{wu}. Ben-Tal and Teboulle
\citep[Theorem~2.1]{bental} gave a geometric account for exact fits
on $d$ rows, and the general
identity reappears as the unbiasedness of volume sampling
\citep[Theorem~5]{derezinski}. The representation gives a lower
bound by counting. What requires proof beyond this
identity is that independent sampling and the two conditional moment
restrictions do not raise the bound. We construct a sequence of laws
under which, with high probability, just one of the possible initial
samples benefits from the additional observations.

For the slope from two observations versus four, uniform predictors
rule out the worst case but do not restore the one-half guarantee
(\cref{sec:ordinary}). We determine the exact infimum for errors
independent of this design in \cref{app:independent}.

\section{Proof of the lower bound}\label{sec:bound}

Fix the data on the event of full rank. For $|S|=d$ let
$D_S=\det(X_S)^2$, and for $|A|\ge d$ let $G_A=\det(X_A^\top X_A)$.
The weights in the averaging identity depend only on the design:
\begin{equation}\label{eq:average}
  G_A=\sum_{\substack{S\subseteq A\\|S|=d}}D_S,\qquad
  G_A T_A=\sum_{\substack{S\subseteq A\\|S|=d}} D_S T_S .
\end{equation}
The first equality is Cauchy--Binet. For the second, replace column
$j$ of $X$ by $Y$ to form $Z$. The matrix $X_A^\top Z_A$ is the
normal matrix with its $j$th column replaced by the right side of the
normal equations. Cramer's rule and Cauchy--Binet give
\[
  G_A(\widehat\beta_A)_j
  =\det(X_A^\top Z_A)
  =\sum_{\substack{S\subseteq A\\|S|=d}}\det(X_S)\det(Z_S).
\]
On a square subsystem the least squares fit solves the equations
exactly, so a second application of Cramer's rule makes each summand
$D_S(\widehat\beta_S)_j$. Taking the contrast proves \cref{eq:average}.

In the line example the determinant of a pair of rows is the
difference of their predictors, up to sign. The slope from all the
observations therefore averages the pair slopes with weights
proportional to the squared predictor gaps. Two nearby predictors
can give a very large slope but contribute very little weight.

We say that $A$ \emph{benefits} from refitting, or simply benefits,
if $|T_A-\theta|\ge |T_{[n]}-\theta|$, and that it \emph{fails}
otherwise. Let $N_m$ count the sets of size $m$ that benefit. Since the full contrast
is a convex combination of the contrasts on $d$ rows, its distance
from the target cannot exceed their largest distance. Thus $N_d\ge1$.
Exchangeability gives the exact identity
\begin{equation}\label{eq:count}
  p_{m,n}=\frac{\EE N_m}{\binom nm} .
\end{equation}
Indeed, permute the observations uniformly at random after seeing
the data. Neither the full fit nor the count changes. Each set of
size $m$ is equally likely to occupy the first $m$ positions, so the
conditional probability of success is the fraction of sets that
benefit.
Here the sets receive equal probabilities, regardless of their
determinants. Averaging over the data restores the original sampling
law by exchangeability. This proves the lower bound in
\cref{thm:main} without any moment assumption.

Ties matter even inside the bounded class of \cref{thm:main}. Let
the errors be zero with probability $1-\delta$ and $\pm1$ with
probability $\delta/2$ each, for $0<\delta<1$. The variance is
$\delta$, yet with probability $(1-\delta)^n$ all errors vanish and
all fits are exact, so the probability of strict improvement tends
to zero with $\delta$. Suppose instead that the conditional law of
$Y_i$ given $X_i$ has no atoms. Then for every fixed nonzero $c$
and fixed $\theta$, the probability of strict improvement,
$\PP\{|T_{[n]}-\theta|<|T_{[d]}-\theta|\}$, is also at least
$1/\binom nd$. Indeed, no set of size $d$ is strictly farther from
the target than the full fit only if all the $T_S$ agree: a convex
combination with positive weights attains the largest absolute
deviation of its terms only when they are equal. Given the design,
fix $S$ of size $d$, choose $i\in S$ whose response has a nonzero coefficient in $T_S$
and replace $i$ by a row outside $S$. The new contrast does not
depend on $Y_i$, so the two contrasts differ almost surely.

For an initial sample larger than $d$, sum both identities in
\cref{eq:average} over all $A$ of size $m$. Each $S$ occurs
$\binom{n-d}{m-d}$ times, so cancellation gives Wu's representation
\citep[Theorem~1]{wu}
\[
  T_{[n]}=\frac{\sum_{|A|=m}G_A T_A}{\sum_{|A|=m}G_A}.
\]
Again $N_m\ge1$ and $p_{m,n}\ge1/\binom nm$.

With one coefficient, the argument that opened \cref{sec:intro}
extends from two halves to any number of equal blocks. If $d=1$ and
$m$ divides $n$, partition $[n]$ into $n/m$ blocks of size $m$.
Both sums in \cref{eq:average} now run over single rows, so
$T_{[n]}$ is the average of the block contrasts with weights $G_A$.
At least one block benefits. Each has probability $p_{m,n}$ of
doing so by exchangeability, and the union bound gives
$p_{m,n}\ge m/n$. From five observations to ten this is $1/2$,
compared with $1/\binom{10}5=1/252$.

For $m=d$, \cref{eq:count} tells us exactly what
to construct: the expected number of sets that benefit must approach one.

\section{Sharpness}\label{sec:sharp}

We first arrange that the contrast on a square subsystem is the sum
of its predictors. The largest such sum is easy to identify. The
issue is whether the full contrast lies above the \emph{second}
largest sum. To decide this we need the first term that distinguishes
sets sharing the largest $d-1$ predictors.

Draw independent uniforms $U_i$ on $(0,1)$ and set $x_i=U_i^t$ for
integers $t>1$. Use the same uniforms for all $t$. Take rows
$(1,x_i,\ldots,x_i^{d-1})$ and, for now, responses $x_i^d$. Estimate
the coefficient of degree $d-1$ with target zero. Almost surely the
predictors are distinct, so all square subsystems are nonsingular.
Relabel in decreasing order $x_1>\cdots>x_n$ for the calculation of
$N_d$ only. The order does not depend on $t$, and $x_{j+1}/x_j\to0$
for each $j<n$, since the ratio is the $t$th power of a fixed number
strictly between zero and one. In particular the ordering here is
not a rule for selecting the initial rows. Those rows still come
first in the original sampling order.

\begin{lemma}\label{lem:expansion}
Along every such sequence of predictors, with $B=\sum_{i<d}x_i$,
\[
  T_{[n]}=B+\frac{x_d}{n-d+1}+o(x_d).
\]
Eventually the only set of size $d$ that benefits consists of the
largest $d$ predictors.
\end{lemma}

\begin{proof}
On $S$ of size $d$, the fitted polynomial is
$\zeta^d-\prod_{i\in S}(\zeta-x_i)$: it has degree at most $d-1$ and takes the
prescribed values at the nodes. Its coefficient of $\zeta^{d-1}$ is
$T_S=\sum_{i\in S}x_i$. To evaluate the weights, let $\nu_i(S)$ be
the number of elements of $S$ that precede $i$. Each difference of two nodes factors into
the larger node times one minus the ratio of the smaller to the
larger. The node $x_i$ is the larger one in exactly $d-1-\nu_i(S)$
differences. Thus the squared
Vandermonde determinant factors as
\[
  D_S=\prod_{i\in S}x_i^{2(d-1-\nu_i(S))}
       \prod_{\substack{i,j\in S\\i<j}}(1-x_j/x_i)^2 .
\]
The second product tends to one uniformly over the finitely many
sets. Divide all weights by $H=\prod_{i<d}x_i^{2(d-i)}$, interpreting
empty products as one. Each of the $n-d+1$ sets containing all the
first $d-1$ indices has normalized weight $1+o(1)$. Its contrast
minus $B$ is $x_j$ for its remaining index $j\ge d$.

For any other set, let $\ell<d$ be the first missing index. Then
$\nu_i(S)=i-1$ for $i<\ell$, and every later element of $S$ has
index at least $\nu_i(S)+2$. Consequently
\[
  \frac{D_S}{H}
  \le \prod_{i=\ell}^{d-1}\left(\frac{x_{i+1}}{x_i}\right)^{2(d-i)}
  \le \left(\frac{x_d}{x_\ell}\right)^2 .
\]
The last inequality drops all powers in excess of two and telescopes
the remaining ratios. Subtracting $B$ cancels the first $\ell-1$ terms
of $T_S$; all remaining terms are at most $x_\ell$ in magnitude. Thus
the normalized weight times $|T_S-B|$ is $O(x_d^2/x_\ell)=o(x_d)$.
Without centering, the corresponding bound for $\ell>1$ would contain
$x_1(x_d/x_\ell)^2$, which can dominate $x_d$.

In the weighted average of $T_S-B$, the normalized denominator
therefore tends to $n-d+1$. The numerator is $x_d+o(x_d)$, since
every $x_j$ with $j>d$ is $o(x_d)$. This proves the expansion,
including $d=1$ when $B=0$. The two largest sums are $B+x_d$ and
$B+x_{d+1}$. As $n>d$, the full contrast eventually lies strictly
between them. All sums are positive, so only the set with the
largest sum benefits.
\end{proof}

For a line, the full slope is $x_1+x_2/(n-1)+o(x_2)$. Only the
pair with slope $x_1+x_2$ lies above it.

The temporary responses have positive conditional mean. We now
correct their first two moments without changing the comparison on
most samples. Put $\delta=1/t$ and $\eta=\delta x^d/2$ at predictor $x$.
Given $x$, draw the response $Y$ with probabilities
\[
\begin{aligned}
  \PP(Y=\eta\mid x)&=1-\delta,\\
  \PP(Y=\pm1\mid x)&=
     \tfrac12\{\delta-(1-\delta)\eta^2\mp(1-\delta)\eta\},\\
  \PP(Y=0\mid x)&=(1-\delta)\eta^2 .
\end{aligned}
\]
They sum to one and are nonnegative since $\eta+\eta^2\le3\delta/4$.
The difference of the two sign probabilities cancels $(1-\delta)\eta$;
their sum adds to $(1-\delta)\eta^2$ to give $\delta$. Hence the
conditional mean is zero and the conditional variance is $\delta$.
Both conditional moments are constant in $x$ and therefore remain
the same on conditioning only on the row. This last observation also
covers $d=1$, when the row consists of the intercept alone.

Use a fresh independent uniform on $(0,1)$ for each observation,
fixed across $t$, choosing $\eta$ when it exceeds $\delta$ and partitioning the
remaining interval according to the other three probabilities.
Almost surely all observations eventually take this branch. Their
responses then differ from the temporary ones by the same positive
factor, so \cref{lem:expansion} gives $N_d\to1$ almost surely. The
counts are bounded by $\binom nd$, and bounded convergence in
\cref{eq:count} gives the desired limit.

Finally choose an invertible matrix $M$ with last row $c^\top$.
Replacing the design $X$ by $XM$ transforms every fitted vector to
$M^{-1}\widehat\beta_S$, so the new contrast equals the old last
coefficient. Adding $XM\beta$ to the responses shifts every contrast
by $\theta$ and preserves the conditional variance. Both variables
remain bounded. For a prescribed variance $\sigma^2$, multiply the
responses by $\sigma\sqrt t$ before adding $XM\beta$. This scales
every contrast error by the same positive factor and leaves each
law bounded. This completes the proof of \cref{thm:main}.

The same construction limits what can be guaranteed for larger
initial samples.

\begin{proposition}\label{prop:larger}
Fix $d<m<n$, $c,\beta\in\RR^d$ with $c\ne0$, and
$\theta=c^\top\beta$. Take the infimum of $p_{m,n}$ over all laws
of independent identically distributed pairs for which every $d$
rows are linearly independent almost surely, or over the subclass
of bounded pairs with the two conditional moments in
\cref{thm:main}. In either case
\[
  \binom nm^{-1}\le \inf p_{m,n}\le \frac{\binom md}{\binom nd}.
\]
If $d=1$ and $m$ divides $n$, then $\inf p_{m,n}=m/n$.
\end{proposition}

\begin{proof}
The lower bounds were proved in \cref{sec:bound} for the larger
class. For the upper bound, return to the ordered predictors and
the temporary responses, and let $|A|=m$. If $[d]\subseteq A$, the
predictors in $A$ again have successive ratios tending to zero and
the same $d$ largest values. \Cref{lem:expansion} applied to these
$m$ predictors gives $T_A=B+x_d/(m-d+1)+o(x_d)$, which eventually
exceeds $T_{[n]}$ because $m<n$. If $A$ omits some index in $[d]$,
every $S\subseteq A$ of size $d$ has $T_S\le B+x_{d+1}$ once
$x_d+x_{d+1}<x_{d-1}$, a condition needed only for $d\ge2$. Hence
eventually $0<T_A\le B+x_{d+1}<T_{[n]}$. The sets that benefit are therefore
exactly the $\binom{n-d}{m-d}$ sets containing $[d]$, and none ties.
Their share is $\binom md/\binom nd$. The moment correction, the
change of coordinates and the shift act on fits of every size as
before, so bounded convergence in \cref{eq:count} gives
$p_{m,n}\to\binom md/\binom nd$ inside the subclass. For $d=1$
this limit is $m/n$.
\end{proof}

For a line refitted from three observations to four, the infimum
thus lies between $1/4$ and $1/2$.

\section{Ordinary designs}\label{sec:ordinary}

How much of the effect survives without widely separated predictors?
Consider a line with an intercept and four independent uniform
predictors on $[0,1]$. The geometry of the four points improves the
guarantee for the slope. It still falls short of one half, even with
symmetric errors independent of the predictors.

\begin{proposition}\label{prop:uniform}
For this design, $p_{2,4}\ge5/18$ for every conditional response law
and every slope target. There is a bounded symmetric error law such
that independent draws from it, independent of the design, give
$p_{2,4}<0.484$ at the true slope.
\end{proposition}

\begin{proof}
Subtract the target times the predictor from each response, so the
target becomes zero. Order the predictors $x_1<x_2<x_3<x_4$, carrying
the responses $y_i$ along, and write $s_{ij}=(y_j-y_i)/(x_j-x_i)$
for $i<j$. Any secant slope is a weighted average of the adjacent
slopes it spans, with weights proportional to the successive gaps.
Thus at least one adjacent pair benefits: the largest absolute slope is
attained by an adjacent pair, and it dominates the full slope in
absolute value by \cref{eq:average}.

Suppose now that $x_2<\bar x<x_3$. We show that some nonadjacent
pair must also benefit. Write $\mu_i=|x_i-\bar x|$. Match each inner point to the
opposite outer point, leaving mass
\[
  \chi=\mu_1-\mu_3=\mu_4-\mu_2
  =\tfrac12(x_2-x_1+x_4-x_3)>0
\]
to match the two extremes. More explicitly, for any numbers
$y_1',\ldots,y_4'$,
\[
  \sum_i(x_i-\bar x)y_i'
  =\mu_3(y_3'-y_1')+\mu_2(y_4'-y_2')+\chi(y_4'-y_1').
\]
The normal equations for the intercept and slope give the full
slope as $\sum_i(x_i-\bar x)y_i/\sum_i(x_i-\bar x)x_i$.
Apply the identity to $y$ and to $x$ and divide the first result
by the second. The full slope is a convex combination of $s_{13}$,
$s_{24}$ and $s_{14}$, with each mass multiplied by its predictor
gap before normalization. None of these three pairs is adjacent,
so a second pair benefits regardless of the responses.

Conditional on the extremes, rescale them to zero and one. The
ordered inner points $(u,v)$ are uniform on $0<u<v<1$, since the joint
density of the ordered sample is constant on its simplex. The
rescaled mean $(1+u+v)/4$ falls below $u$ precisely when
$(1+v)/3<u<v$. This interval is nonempty only for $v>1/2$.
Integrating its length against the constant density gives probability
\[
  2\int_{1/2}^1\left(v-\frac{1+v}{3}\right)\,dv=\frac16 .
\]
Reflection gives the same probability above $v$. The mean therefore
lies between the inner points with probability $2/3$, and
\cref{eq:count} gives $p_{2,4}\ge(1+2/3)/6=5/18$.

For the other direction return to the original labels, take zero
intercept and slope and let
$y_i=\xi_i V_i^t$, where the $\xi_i$ are fair signs and the $V_i$
are uniform on $(0,1)$, all independent of each other and of the
design. Keep the draws fixed as $t$ increases. Divide every response
by the largest magnitude, attained at a unique index $I$ almost
surely. In the limit only the response at $I$ survives. The absolute
full slope tends to
\[
  \frac{|x_I-\bar x|}{Q},\qquad Q=\sum_i(x_i-\bar x)^2,
\]
which is positive almost surely by absolute continuity. The three
pairs not containing $I$ have slopes tending to zero.

Choose a partner $J$ uniformly among the other three indices,
independently of the design. With probability $1/6$ the chosen
pair occupies the two extremes. Conditional on these extremes,
rescale affinely so that $x_I=1$ and $x_J=0$, reflecting if needed.
The other predictors $u,v$ are independent uniforms on $(0,1)$.
The limiting absolute pair slope is one, so the pair fails if
$1-\bar x>Q$ in these coordinates.
Writing $h=u-1/4$ and $k=v-1/4$ gives
\[
  4(1-\bar x-Q)=\tfrac14-(3h^2-2hk+3k^2).
\]
The quadratic form is at most $4(h^2+k^2)$. The disk
$h^2+k^2<1/16$ thus guarantees eventual failure, on an event of
probability $(1/6)(\pi/16)=\pi/96$.

The expected number of pairs containing $I$ that benefit is three times
the probability that $\{I,J\}$ benefits. Applying reverse Fatou to
its indicator and bounded convergence to the three pairs not containing
$I$, we obtain from \cref{eq:count}
\[
  \limsup_{t\to\infty}p_{2,4}
  \le \frac36\left(1-\frac{\pi}{96}\right)
  =\frac12-\frac{\pi}{192}<0.484 .
\]
Hence some finite $t$ suffices.
\end{proof}

How far below one half can independent errors take us?
\Cref{thm:independent} shows that the limiting configuration with one
dominant error is extremal. The exact infimum over independent,
identically distributed errors is $p_*\simeq0.476996$. This is a
numerical evaluation of the integral in \cref{app:independent};
none of the inequalities rely on rounding.

Errors that depend on the design can go lower, even with a linear
conditional mean and constant variance. Keep the four uniform
predictors and take the true slope to be zero. Given $x$, draw $Y$
from the four-point law of \cref{sec:sharp} with $\delta=1/t$ and
$\eta=\delta x^t/2$. The conditional mean is zero and the
conditional variance is $\delta$. With probability $(1-\delta)^4$
all four responses equal $\eta$, and the comparisons are those for
responses $x_i^t$. In that case divide by the largest response. As
$t\to\infty$ only the response at the largest predictor survives,
the full slope tends to a positive limit, and the three pairs that
omit this predictor have slopes tending to zero. For the pair
joining the two extremes, the other two predictors are again
independent uniforms on $(0,1)$ after rescaling, and the disk
$h^2+k^2<1/16$ again guarantees eventual failure. Its area is
$\pi/16$. Counting the remaining two pairs as benefiting, we obtain
\[
  \limsup_{t\to\infty}p_{2,4}\le\frac{3-\pi/16}{6}
  =\frac12-\frac{\pi}{96}<0.468 .
\]
The infimum over this class therefore lies below $p_*$.

For comparison, suppose the errors are independent centered Gaussians
of common positive variance, independent of the design. For any of
our nested fits at the true contrast, condition on the design and
denote the old and full errors by $e_m=T_{[m]}-\theta$ and
$e_n=T_{[n]}-\theta$, with variances $\sigma_m^2$
and $\sigma_n^2$. Both errors are linear in the observation errors,
and $X^\top$ maps each of their coefficient vectors, padded with
zeros for $e_m$, to $c$. The vector for
$e_n$ is $X(X^\top X)^{-1}c$ and lies in the column space of $X$.
Thus the difference of the two vectors
is orthogonal to it. With uncorrelated errors of common variance,
this already makes $e_m-e_n$ and $e_n$ uncorrelated and gives
$\operatorname{Var}(e_m-e_n\mid X)=\sigma_m^2-\sigma_n^2$. Joint
normality makes them independent. If $\sigma_m^2=\sigma_n^2$,
the fits tie almost surely. Otherwise $e_m\ne e_n$ almost surely, so
success means $(e_m-e_n)(e_m+e_n)\ge0$, equivalently
$e_n/(e_m-e_n)\ge-1/2$.
The ratio of two independent standard
normals is standard Cauchy by uniformity of the polar angle. Rescaling
therefore gives
\[
  \PP(|e_n|\le |e_m|\mid X)
  =\frac12+\frac1\pi\arctan\!\left(\frac{\sqrt{\sigma_m^2/\sigma_n^2-1}}{2}\right).
\]
In particular, the variance comparison alone cannot explain the
difference between the Gaussian case and \cref{prop:uniform}.

\section{Scope}\label{sec:scope}

The infimum in \cref{thm:main} varies the law at fixed sample sizes.
It says nothing about inconsistency under one law. In the sharpness
example the common response shrinks toward zero, and very small
differences in error decide which fit is closer. The errors are
also far from Gaussian. Given $x$, their fourth moment lies between
$\delta-\delta^2/4$ and $\delta$, because it falls short of
$\delta$ by $(1-\delta)(\eta^2-\eta^4)$ and $\eta\le\delta/2$. The
standardized fourth moment is therefore between $t-1/4$ and $t$,
and rescaling to a fixed variance does not change it.

Population conditioning alone does not prevent the worst case.
Orthonormalize $1,x,\ldots,x^{d-1}$ in that order under the law
of $x=U^t$. The population second moment matrix becomes the identity,
while all fitted leading coefficients change by a common factor.
For $d\ge2$ the second column is standardized $x$ up to sign.
Since $\EE x^j=1/(jt+1)$, its essential supremum in absolute value
is $\sqrt{2t+1}$, unbounded as $t$ grows. For $d=1$ the row is
constant. Even with uniform predictors standardized as
$\sqrt{12}(x-1/2)$, all four points can land in an arbitrarily short
interval, leaving the empirical matrix nearly singular.

For uniform predictors with errors allowed to depend on the design,
our bounds place the infimum between $5/18$ and
$1/2-\pi/96$, whether or not the moment conditions of
\cref{thm:main} are imposed. Except when $d=1$ and $m$ divides $n$, the exact
infimum for $m>d$ in \cref{prop:larger} is also open. A separate question is what guarantee
holds if one conditions on an upper bound for the condition number
of the realized design, rather than specifying the population law.

\section*{Formal verification and reproducibility}
The \href{https://github.com/storopoli/papers/tree/main/2027-01-04-least-squares-closeness}{accompanying source}
contains the proofs in Lean~4 \citep{moura} with Mathlib
\citep{mathlib} and the Python program
\texttt{constant.py} for the numerical value of $p_*$. The Lean
proof of \cref{thm:main} gives the lower bound for exchangeable rows
and proves sharpness in the subclass generated by two independent
uniforms, also for a fixed variance. It verifies the two error moments by integration over the
second uniform at each fixed first input. It proves uniqueness for
sufficiently separated inputs directly, without the expansion in
\cref{lem:expansion}. It also verifies the bound $m/n$ for $d=1$
and the deterministic two-pair
argument in \cref{prop:uniform}. The conditional-expectation
translation of the moment identities, the remarks on ties and
strict improvement, the other bounds for $m>d$ in
\cref{prop:larger}, the fourth-moment bound,
the probability calculations for uniform predictors, the Gaussian
comparison and the appendix are not formalized.

No empirical data or human participants were involved. This work
received no funding. The author declares no competing interests.

\section*{Use of artificial intelligence}
The author chose the question and wrote the initial draft. AI frontier models
searched the literature, checked references, checked the arguments,
wrote the Lean and Python code, and reviewed and typeset the paper.
The author verified the correctness of all results and proofs, including the formal verification.

\appendix
\crefalias{section}{appendix}
\section{Uniform predictors and errors independent of the design}\label{app:independent}

The example in \cref{prop:uniform} makes one error dominate the
other three. We show that this is the worst possible configuration
when the errors are independent of the predictors.

\begin{proposition}\label{thm:independent}
Let $Y_i=\alpha+\theta x_i+\varepsilon_i$ for four independent uniform
predictors on $[0,1]$. Suppose the error vector is exchangeable and
independent of the design. For the slope with an intercept,
\[
  p_{2,4}\ge p_*=\frac{1-L}{2},\qquad
  L=\frac16\iint_E\frac{du\,dv}{R(u,v)^3},
\]
where $R(u,v)=\max(1,u,v)-\min(0,u,v)$ and
\[
  E=\{(u,v)\in\RR^2:3h^2-2hk+3k^2<1/4\},\qquad
  h=u-1/4,\quad k=v-1/4 .
\]
Equality holds precisely when almost surely three errors are equal
and the fourth is different. For independent identically distributed
errors the infimum is unattained, but remains $p_*$ even for bounded
symmetric errors with continuous densities.
\end{proposition}

\begin{proof}
Subtract the true line and call the resulting responses $y_i$.
Exchangeability gives $6p_{2,4}=\EE N_2$ as in \cref{eq:count}.
We average over the six pairs \emph{before} conditioning on $y$.
Write $W(y)=\EE(N_2\mid y)$; the predictors retain their independent
uniform law. With constant responses all six pairs benefit. Otherwise permute the
responses and rescale affinely to obtain
\[
  y=(0,a,b,1),\qquad 0\le a\le b,\quad a+b\le1,
\]
reflecting about $1/2$ if necessary. Indeed, a permutation of the
responses can be absorbed by relabeling the independent predictors.
Subtracting the smallest response leaves every slope unchanged, and
division by the range multiplies all slopes by the same positive
factor. Reflection followed by reversing the order replaces $a,b$
by $1-b,1-a$ and preserves absolute slopes up to relabeling. Write
\[
  K=\sum_i(y_i-\bar y)^2
   =\tfrac34-\tfrac12(a+b)+\tfrac34(a^2+b^2)-\tfrac12ab .
\]
Any four numbers have centered sum of squares
at most the square of their range: centering at their midrange already gives this bound.
Thus $K\le1$. We need two estimates for a pair of absolute response
gap $g$. For a small gap we count the designs on which the pair
must benefit. For a large gap it is easier to describe exactly where
the pair fails and bound the area of that set.

\medskip\noindent\emph{Small gaps.}
The two extreme predictors alone give $Q$ at least half the squared
predictor range, since their midpoint
minimizes the sum of squared distances to a common center.
By Cauchy--Schwarz the absolute full slope is at most $\sqrt{K/Q}$,
so the pair benefits if its
predictor gap divided by the range is at most $\tau=g/\sqrt{2K}$. The same
two-point inequality gives $\tau\le1$.

Conditional on the extreme values, the rescaled predictors are zero,
one and two independent uniforms in random order. Indeed, given the
extreme labels and values, the other two predictors have constant
joint density on the square between those values. Equivalently,
randomly permute $(0,1,U_1,U_2)$ for independent uniforms $U_1,U_2$.
The selected pair is uniform over the six pairs of these entries.
Four pairs join an extreme to $U_1$ or $U_2$ and have uniform gaps. The interior
pair has gap at most $\tau$ with probability $1-(1-\tau)^2$, by removing
two triangles from the unit square. Ignoring the extreme pair gives
a probability of benefiting at least
\[
  \varphi(\tau)=\frac{4\tau+2\tau-\tau^2}{6}=\tau-\tau^2/6 .
\]
Since $\varphi$ increases on $[0,1]$, this is at least
$\varphi(g/\sqrt2)\ge g(1/\sqrt2-1/12)>3g/5$ for $g>0$.
If $b\le1/2$, convexity of $K$ as a squared norm bounds it by
$3/4$ on the triangle with vertices $(0,0),(0,1/2),(1/2,1/2)$:
the vertex values are $3/4,11/16,1/2$. For $g\le b$ we then have
$\varphi(\tau)\ge\varphi(g\sqrt{2/3})\ge g(\sqrt{2/3}-1/18)\ge3g/4$.
The last numerical comparisons follow by squaring
$1/\sqrt2>41/60$ and $\sqrt{2/3}>29/36$.

\medskip\noindent\emph{Large gaps.}
For $g>0$ put the selected pair first, smaller response first.
Normalize its responses to zero and one by an affine map of all
responses. Separately map its predictors to zero and one in the
same order. This preserves the comparison even if the predictor
order is reversed. Write the transformed predictors as $(0,1,u,v)$.
Unlike the preceding normalization, this one allows either remaining
point to fall outside $[0,1]$. The original predictors are
\[
  (\lambda,\lambda+\gamma,\lambda+\gamma u,\lambda+\gamma v).
\]
The Jacobian in $(\lambda,\gamma,u,v)$ is $|\gamma|^2$, by subtracting the
first row from the others. For signed spacing $\gamma$ the four entries
span an interval of length $|\gamma|R$. To fit it inside $[0,1]$, the
translation $\lambda$ can vary over an interval of length
$\max(1-|\gamma|R,0)$.
The density of $(u,v)$ is therefore
\[
  2\int_0^{1/R}\gamma^2(1-\gamma R)\,d\gamma=\frac{1}{6R^3}.
\]
Set
\[
  \Gamma=\frac14\begin{pmatrix}3&-1\\-1&3\end{pmatrix},\qquad
  r=\Gamma^{1/2}(u-1/2,v-1/2)^\top ,
\]
and define $w$ analogously using the last two normalized responses.
After centering, each normalized vector is
$(-1/2,1/2,0,0)^\top$ plus a linear combination of the centered
third and fourth coordinate vectors, with coefficients given by
the last two entries minus $1/2$. These coordinate vectors have
Gram matrix $\Gamma$ and are orthogonal to the first term. Thus the
centered sums of products satisfy
\[
  S_{xx}=\tfrac12+|r|^2,\qquad S_{xy}=\tfrac12+r^\top w,\qquad
  K/g^2=\tfrac12+|w|^2 .
\]
Here $K/g^2$ is the centered sum of squares after normalizing the
responses. The pair slope is one, so failure requires $|S_{xy}|>S_{xx}$.
This means either $r\in\Omega(w)=\{r:|r|^2<r^\top w\}$ or
$|r+w/2|^2<|w|^2/4-1$. If $K/g^2\le9/2$ the second disk is empty.
The first has center $w/2$ and radius $|w|/2$ by completing the
square. Since $R\ge1$ and $\det\Gamma=1/2$, the density of
$r$ is at most $\sqrt2/6$, giving failure probability at most
\[
  C(K/g^2-1/2),\qquad C=\pi\sqrt2/24<3/16
  \quad(\pi<22/7,\ \sqrt2<10/7).
\]

\medskip\noindent\emph{The spike.}
For $y=(0,0,0,1)$ the three zero-gap pairs fail almost surely:
the full slope vanishes only when the exceptional predictor equals
the sample mean. For each remaining pair $|w_0|=1/2$, where $w_0$
denotes its spike vector: the normalized responses are $(0,1,0,0)$,
so $K/g^2=3/4$. Now $S_{xy}=1-(1+u+v)/4$ and
$S_{xx}=1+u^2+v^2-(1+u+v)^2/4$. Expanding gives
$4(S_{xy}-S_{xx})=1/4-3h^2+2hk-3k^2$, so the failure probability
is exactly $L$. In particular the integral counts failures even when
the selected pair does not span the sample. The disk $h^2+k^2<1/16$
lies in the unit square, where $R=1$,
and in $E$, since the quadratic form is at most $4(h^2+k^2)$.
Hence $L\ge\pi/96$ and the spike gives
$W_*=3(1-L)\le3-\pi/32<93/32$.

\medskip\noindent\emph{Near the spike: $b\le1/3$.}
For each pair containing the last response, $g\ge1-b$ and
$K/g^2\le(1-b)^{-2}\le9/4$, so only
$\Omega(w)$ matters. If the other response is $q$, the normalized
responses differ from their spike counterparts by zero on the pair
and by $(y_i-q)/(1-q)$ elsewhere. Each difference lies in
$[-q,b-q]/(1-q)$. The centered difference has squared norm
$|w-w_0|^2$ by the Gram representation, since the common first term
cancels. The range bound gives $\rho=|w-w_0|\le b/(1-b)$.

The density is unchanged by this perturbation, but not constant,
so we must bound the area gained without subtracting the area lost.
For an angle $\psi$ write
$P_w(\psi)=(w^\top(\cos\psi,\sin\psi)^\top)_+$, where the subscript
denotes the positive part. On the ray from the origin at angle
$\psi$, membership
in $\Omega(w)$ holds exactly up to distance
$P_w(\psi)$. Since $w=w_0+(w-w_0)$,
$P_w(\psi)\le P_{w_0}(\psi)+P_{w-w_0}(\psi)$.
Squaring gives a cross term bounded
after integration by Cauchy--Schwarz. Indeed
$\int_0^{2\pi}P_w(\psi)^2\,d\psi=\pi|w|^2/2$ by integrating squared
cosine over a half circle. The added area is therefore
\[
  \tfrac12\int_0^{2\pi}\bigl(P_w(\psi)^2-P_{w_0}(\psi)^2\bigr)_+\,d\psi
  \le \tfrac\pi4(2|w_0|\rho+\rho^2).
\]
Multiplying by the density bound gives extra failure probability at most
$C(\rho+\rho^2)\le Cb/(1-b)^2$ per pair. The other three gaps
$a,b,b-a$ sum to $2b$ and each is at most $1/2$. The small-gap
estimate and $C<3/16$ give
\[
  W-W_*\ge\tfrac32 b-3C b/(1-b)^2
  \ge b(3/2-81/64),
\]
strictly positive unless $b=0$.

\medskip\noindent\emph{Away from the spike: $b\ge1/3$.}
Take pairs $(1,4),(2,4)$ and either $(1,3)$ or $(3,4)$, choosing
the larger third gap $\kappa=\max(b,1-b)$. We claim
\[
  \Phi=K\{1+(1-a)^{-2}+\kappa^{-2}\}\le9/2 .
\]
At fixed $b$, $\Phi$ is convex in $a$. Indeed, with
$\omega=1-b+3b^2/4=2/3+(3/4)(b-2/3)^2$,
\[
  \frac{K}{(1-a)^2}=\frac34-\frac{1-b/2}{1-a}+\frac{\omega}{(1-a)^2},\qquad
  \frac{\partial^2}{\partial a^2}\frac{K}{(1-a)^2}
  =\frac{6\omega-2(1-b/2)(1-a)}{(1-a)^4}>0 .
\]
The numerator is at least $4-2=2$ since $1-a\le1$.
The remaining terms of $\Phi$ are positive multiples
of the convex function $K$. Since $0\le a\le\min(b,1-b)=1-\kappa$,
it suffices to check $a=0,1-\kappa$. Substitution bounds $\Phi$ respectively by
\[
\begin{aligned}
  \Phi_0(\kappa)&=(3/4-\kappa/2+3\kappa^2/4)(2+\kappa^{-2}),\\
  \Phi_1(\kappa)&=(2\kappa^2-2\kappa+1)(1+2\kappa^{-2}).
\end{aligned}
\]
Both bounds are exact for $b=\kappa$; for $b=1-\kappa$ the displayed factors
bounding $K$ exceed it by $(2\kappa-1)/4$ and $(\kappa-1/2)^2$, respectively.
Both functions are convex on $[1/2,1]$:
$\Phi_0''=3+(9/2-\kappa)/\kappa^4$ and $\Phi_1''=4+(12-8\kappa)/\kappa^4$.
Their endpoint values are $(33/8,3)$ and $(9/2,3)$, proving the claim.

Each selected ratio $K/g^2$ is therefore at most $9/2$, and the total
failure probability on these pairs is at most $C(\Phi-3/2)\le3C$. For $b\le1/2$
choose $(3,4)$; the remaining gaps $a,b,b-a$ contribute at least
$3b/2\ge1/2$ to $W$. Otherwise the remaining gaps
$a,b-a,1-b$ contribute at least $3/5$. Hence
$W\ge3-3C+1/2>47/16>W_*$.

Thus $W\ge W_*$ with equality only at a spike up to the initial
transformations. Taking expectations and dividing by six proves
the bound and equality criterion. A uniformly permuted
spike attains it. Independent identically distributed errors cannot:
an atom allows four equal draws with positive probability, while
an atomless law precludes equal draws almost surely. Finally take independent fair signs
times $V_i^t$, with independent $V_i$ of density proportional to
$(v-1/2)(1-v)$ on $[1/2,1]$, independent of signs and design.
Each finite positive integer $t$ gives a bounded symmetric law with
continuous density: the power map has positive derivative throughout
the interval and the original density vanishes at both endpoints.
Fix the draws across $t$. Dividing by the signed error of largest
magnitude gives a spike in the limit almost surely, since every
other magnitude is then a power of a ratio below one. Limiting ties
require zero covariance or an ellipse boundary, both null events.
Bounded convergence of the six indicators gives $p_{2,4}\to p_*$.
\end{proof}

\bibliographystyle{unsrtnat}
\bibliography{refs}
\end{document}